\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{ink}{RGB}{23,67,107}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{
 pdftitle={Fixed-function direct sum fails in number-on-forehead communication},
 pdfauthor={Shiwei Chen},
 pdfsubject={Interactive lifting and sharp bounds for two-party tree lookups},
 pdfkeywords={randomized communication, direct sum, strong direct product, lifting, XOR}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\KL}{D_{\rm KL}}
\newcommand{\IC}{\operatorname{IC}}
\newcommand{\IP}{\operatorname{IP}}

\newcommand{\MAJ}{\operatorname{MAJ}}

\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Rnof}{R^{(p)}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\title{\bfseries\LARGE Fixed-function direct sum fails in\\
number-on-forehead communication\\[5pt]
\large Interactive lifting and sharp bounds for two-party tree lookups}
\author{Shiwei Chen\\[3pt]
\small Nanjing Tech University, Nanjing 211816, China\\
\small \href{mailto:zabc@njtech.edu.cn}{\texttt{zabc@njtech.edu.cn}}
\quad \small \href{https://orcid.org/0009-0001-2523-700X}{ORCID 0009-0001-2523-700X}}
\date{\normalsize December 21, 2026}
\begin{document}
\maketitle

\begin{abstract}
For each fixed $p\ge3$ we construct explicit finite total Boolean functions
in the randomized number-on-forehead model. One copy costs $\Theta(2^k)$
bits. At every block length $N\ge 2^{4\cdot 2^k}$, computing the entire
vector costs $\Theta_p(Nk)$ bits at fixed error. The upper bound has
vanishing error on every input vector, even with the function fixed
before $N$ grows. At a sufficiently small multiple of $Nk$, success is
exponentially small on a specified distribution. This separates the
two possible scales for a strong direct product.

A player who sees a table of pairs can check a promise throughout the
table while missing part of the address. We show how to simulate all
such players interactively. A second simulation lifts arbitrary-round
two-party protocols through a finite-field generalized inner product.
For two parties we give a total Boolean function for each sufficiently
large $N$ with a direct sum saving of order $\log N/\log\log N$.
We prove a matching ceiling for a class of tree lookups with unbounded
arities, and derive counterexamples for strong XOR and majority
composition in communication complexity.
\end{abstract}

\section{What a block of copies can save}\label{sec:results}

A direct sum comparison needs an order of quantifiers. A uniform
comparison has one constant for all functions and all block lengths.
A fixed-function comparison still uses one constant across functions,
but lets the onset of the lower bound depend on the function. We
separate the latter comparison from an elementary output-count lower
bound in the multiparty model. In the two-party model we quantify
the saving for a family whose members change with the block length.

\paragraph{Conventions.}
In the number-on-forehead (NOF) model of Chandra, Furst and
Lipton~\cite{CFL}, player $i$ sees all input parts except part $i$.
For $N$ copies the entire $i$th column of inputs is hidden from player
$i$. At each public seed a binary blackboard tree specifies speakers,
stopping and the public answer. Only the speaker's bit can use its
view. Local computation and randomness are free. Depth is capped on
every input and every tape. In a promise problem we extend actions
by defaults, retaining the cap everywhere. Write $\Rnof_e(f)$ for
the minimum such depth at error at most $e$ on each legal input.
Write $R_e$ for two parties and omit a subscript $1/3$ when convenient.
In $f^N$ the event of success requires all $N$ answers to be right.
A designated private output can be posted in one bit, or $N$ bits for
a vector. All displayed upper bounds include public answers.

We use finite alphabets and finite random experiments. Public coins
can sample any finite lottery. If only fair bits are available,
finite lotteries can be approximated with arbitrarily small extra
error by rounding their probabilities. Our block constructions use
dyadic laws. A private tape can be publicly sampled and ignored by
others when bounding communication. In information estimates we keep
private tapes private. For inputs $X,Y$, public seed $Z$ independent of
them, and message transcript $T$, internal information means
\[
 \IC_\mu(T)= I_\mu(X;T\mid Y,Z)+I_\mu(Y;T\mid X,Z).
\]
It is at most twice the depth. Logs are binary except for $\ln$.
We use $\TV(P,Q)=\tfrac12\sum|P-Q|$ and Pinsker's inequality
$\TV(P,Q)^2\le(\ln 2)\KL(P\Vert Q)/2$ with divergence in bits.

\begin{theorem}[Fixed-function NOF separation]\label{th:nof}
Fix $p\ge3$. For each sufficiently large integer $k$, put $K=2^k$.
There is a finite total Boolean function $F_k$ such that
\[
 \Rnof_{1/3}(F_k)=\Theta(K),\qquad
 \Rnof_\epsilon(F_k^N)=\Theta_p(N\log K)
 \quad\text{for } N\ge 2^{4K}.
\]
Here $0<\epsilon<1$ is fixed and the minimum $k$ may depend on
$p,\epsilon$. The upper error goes to zero with $N$ uniformly in
this range. At cost at most $c_p N\log K$, for some $c_p>0$,
success is at most $2^{-\Omega_p(N)}$ on an explicit input law.
\end{theorem}

In particular, for every $a>0$ we can first fix one $F_k$, with
arbitrarily large single-copy cost, then succeed on every input with
probability tending to one at cost strictly below $aN\Rnof_{1/3}(F_k)$.
This refutes both the fixed-function direct sum bound with coefficient
$a$ and a strong direct product requiring exponential decay below that
budget. Equivalently, the single-copy communication complexity grows
exponentially in the asymptotic per-copy communication rate.

\begin{theorem}[Interactive field lifting]\label{th:field}
Fix $h\ge2$ and $\lambda>0$. For sufficiently large primes $q$ and
$r\ge\lambda q/\log q$, put
$g(x)=\sum_{j=1}^r\prod_{i=1}^h x_{ij}$ on $(\F_q^r)^h$.
For any partial Boolean $f$ on $\F_q\times\F_q$, on foreheads
$z,x_1,\ldots,x_h$ we have
\[
 R_{1/3}(f)-O_{h,\lambda}(1+\log\log q)
 \ \le\ R^{(h+1)}_{1/6}(f(z,g(x)))\ \le\ R_{1/6}(f).
\]
At common error $1/3$ the two costs agree within constant factors.
The simulation below the explicit depth threshold in
Section~\ref{sec:lift} preserves the order of the two speaking groups.
There is no round restriction.
\end{theorem}

\begin{theorem}[Uniform two-party separation]\label{th:two}
For large powers of two $k$ there are explicit total Boolean $G_k$
with
\[
 R_{1/3}(G_k)=\Theta(k^2),\qquad
 \inf_{\Pi}\sup_\mu \IC_\mu(\Pi)=\Theta(k\log k),
\]
where $\Pi$ ranges over protocols of pointwise error at most $1/3$.
For $2^{4k}\le N<2^{8k}$,
\[
 R_{1/3}(G_k^N)=\Theta(Nk\log k).
\]
The upper bound has whole-vector error $o(1)$, uniformly in this
window. The same constant-error block order holds for XOR, OR and
strict majority. Thus for every sufficiently large integer $N$ some
$G_k$ satisfies
\[
 \frac{N R_{1/3}(G_k)}{R_{1/3}(G_k^N)}
      =\Theta\left(\frac{\log N}{\log\log N}\right).
\]
\end{theorem}

Theorem~\ref{th:ceiling} proves a matching upper bound on the saving
for a class of single-mark tree lookups, even with heterogeneous
heights and arbitrarily large arities. At short block lengths the
saving for the displayed family is bounded by a constant.
Section~\ref{sec:conseq} treats the unrestricted-round, linear-cost
strong XOR assertion and the communication reading of
Sawettamalya's Open Question~2~\cite{Saw}. (Two-party fixed-function
direct sum and zero-error internal information complexity are resolved
separately in~\cite{ChenFixed}.)

\paragraph{Methods and dependencies.}
The proof uses the pointer distribution of Rao and Sinha
\cite[Figure 1]{RS}. We state their Theorem~1.2 below and use it as a
short route to two single-tree bounds. Section~\ref{sec:cuts} also
proves the needed bounds directly. We derive the cylinder estimate
in the tradition of Babai, Nisan and Szegedy~\cite{BNS}, the sampling
bounds and all direct sum reductions here. Thus there is a proof of
each main theorem using only elementary probability, information
inequalities and linear algebra. In particular, no interactive
compression conjecture or recent compression theorem is required.

Multiplexing in NOF protocols was studied by Aharoni and
Kushilevitz~\cite{AK}. For one-way NOF lifting, see Yang and
Zhang~\cite{YZ} and Wang~\cite{Wang}. Our interactive argument
records responses to forced plays of the tree. In the two-party
argument we use ideas from the information embeddings of Barak,
Braverman, Chen and Rao~\cite{BBCR}, protocol sampling of Braverman
and Rao~\cite{BR}, and the lookup construction of Anshu et
al.~\cite{Lookup}. The companion papers~\cite{Chen,ChenFixed} establish, respectively,
uniform and fixed-function direct sum disproofs for two parties; the
present work proves the exponential fixed-function separation for
$p\ge3$ parties, arbitrary-round NOF lifting, and the sharp
$\Theta(\log N/\log\log N)$ window scaling within the two-party
tree-lookup class. Suruga~\cite{Suruga} studies the fixed-task
connection with zero-error information; our block estimates are direct
and finite, without invoking a limiting characterization.

\part{Fixed functions and interactive lifting}

\section{A table with a partially hidden address}\label{sec:table}

Let $E\subseteq\mathcal X\times\mathcal Y$ be a nonempty bipartite
graph, $m=|E|$, and $f:E\to\{0,1\}$. For $d=p-2$, an integer $t\ge2$,
$M=t^2$, let $\mathcal I=[M]^d$ have size $T=M^d$. The input parts are
\[
             \mathbf y,\quad \mathbf x,\quad j_1,\ldots,j_d,
 \qquad \mathbf x\in\mathcal X^{\mathcal I},\quad
        \mathbf y\in\mathcal Y^{\mathcal I},\quad j\in\mathcal I .
\]
Alice sees $\mathbf x,j$, Bob sees $\mathbf y,j$, and helper $a$
sees both arrays and $j_{-a}$. Define the total function
\begin{equation}\label{eq:selector}
 F(\mathbf y,\mathbf x,j)=
 \begin{cases}
 f(x_j,y_j)&\text{if }(x_i,y_i)\in E\text{ for every }i,\\
 0&\text{otherwise}.
 \end{cases}
\end{equation}
All finite product domains here can be encoded by bit strings with
fixed surjective local decoders, so every string has a meaning.
One helper can certify validity in one bit. If any helper also knew
the entire address, it could post the answer in one bit.

\begin{theorem}[Simulation on a selected edge]\label{th:selector}
Fix a public-output protocol of depth $c$ for the table. At each
$e\in E$ choose a uniform address, place $e$ there, and independently
fill all other cells with uniform edges. A two-party protocol given
the two ends of $e$ simulates the blackboard transcript and answer
of this experiment at cost at most $c$, with pointwise TV loss at most
\begin{equation}\label{eq:loss}
 2(m-1)\sqrt{\frac{2m(2^c+2L)}{t}}+\sqrt{\frac{m2^c}{t}},
 \qquad L=2^c+\ceil{\log m}.
\end{equation}
In particular $t\ge100m^3L/\delta^2$ makes the loss less than $\delta$.
For such a table,
\[
 R_{\epsilon+\delta}(f)\le \Rnof_\epsilon(F)
 \quad\text{if }\Rnof_\epsilon(F)\le c,\qquad
 \Rnof_\epsilon(F^N)\le N+R_\epsilon(f^N).
\]
The latter inequality uses a public-answer two-party protocol.
\end{theorem}

\begin{proof}
Fix every original tape, including any private tapes. Tabulate each
helper's response at each of its nodes for every tuple of visible
selectors, using fixed defaults for unreachable views. With arrays
fixed, this is one table $W$ of at most $w=2^cT/M$ bits. A node
already specifies its history, even when the history conveys a hidden
selector. For each possible address $i$, let $A_i,B_i$ be all the
response bits at Alice and Bob nodes, respectively. They are
functions of their separate arrays. Under the reference law take
independent uniform edges $E_i=(X_i,Y_i)$ and put
$Z_i=(E_i,A_i,B_i)$. Each $Z_i$ has entropy at most $L$ since
there are fewer than $2^c$ internal nodes.

Independently in each cell choose a fair side and reveal its side
name and endpoint, obtaining a vector $D$. Order all cells by an
independent random permutation. Set $r=T/t$, choose a uniform
$\ell\in\{0,\ldots,r-1\}$, take $S$ to be the ordered first $\ell$
indices, $j$ the next, and $H=Z_S$. With index choices fixed inside
each information and averaged outside, we have
\begin{align}
 \E I(W;Z_j\mid H,D)&\le w/r=2^c/t, \label{eq:chainone}\\
 \E I(E_j;H,W\mid D)&\le (rL+w)/(T-r)\le (2^c+2L)/t .
 \label{eq:chaintwo}
\end{align}
For \eqref{eq:chainone} sum the chain rule along the first $r$
indices. For \eqref{eq:chaintwo} fix the index prefix. The remaining
edges are independent given $D$, so their individual informations
about $(H,W)$ sum to at most their joint information, bounded by
$rL+w$. Average over the next index. Taking $E_j$ first in $Z_j$
in \eqref{eq:chainone} gives
\begin{equation}\label{eq:erase}
 \E I(W;A_j,B_j\mid H,D_{-j},E_j)\le 2^c/t.
\end{equation}
Indeed the switch at $j$ is independent of everything else once
$E_j$ is fixed and then reveals only a known endpoint.

Fix the indices and $D_{-j}$. Write $P_e$ for the law of $(H,W)$
given $E_j=e$, $P_v$ for the uniform mixture on edges incident to
$v$, and $P_C$ for the uniform mixture on edges of a connected
component $C$. The remaining integrand in \eqref{eq:chaintwo} is
\[
       J_0=\frac1{2m}\sum_{e\in E}\sum_{v\in e}\KL(P_e\Vert P_v).
\]
Every incident edge and star differ by at most $\sqrt{2mJ_0}$ in TV.
Two adjacent edges share a star. In the line graph a simple path
uses at most $m-1$ steps, whence by convexity
\[
       \TV(P_e,P_{C(e)})\le2(m-1)\sqrt{2mJ_0}.
\]
The component is known to each party from its endpoint. On two
disjoint edges the unconditional mixture could lose this information.

Sample the indices and $D_{-j}$ publicly. Both parties use the
same public randomness to draw $(H,W)$ from $P_{C(e)}$. Each now
draws its own array conditional on its endpoint, $D_{-j}$ and its
constraints in $H$, \emph{ignoring $W$ during this draw}. Give
impossible conditions a total default. To check this rule, first
imagine using the true record law $P_e$. Given $e,D_{-j}$ the two
arrays are independent, since every remaining cell has one endpoint
fixed. Specifying $H$ fixes earlier edges and constrains separate
response tables. The constraints therefore preserve independence,
and each conditional law uses only the local endpoint. With the true
record, the sole change is replacing the joint law of $W$ and
$(A_j,B_j)$ given $H,e,D_{-j}$ by the product of its marginals.
By \eqref{eq:erase}, Pinsker and Jensen the loss averaged over the
other choices is at most $\sqrt{m2^c/t}$ on each edge, since each has
probability $1/m$. Changing the record law now costs at most the
first term of \eqref{eq:loss} by \eqref{eq:chaintwo} and Jensen.

Evaluate the tree on these same tables throughout. Alice actually
sends the helper bits on the public path. The cap holds even if
off-promise components differ. Data processing and averaging over
the original tapes prove the simulation, with auxiliary coins excluded
from its output. Substitution gives the stated threshold on $t$.
For the block upper bound, one helper posts all validity bits. On
invalid copies substitute a fixed legal pair and overwrite its answer
by zero. Apply the given two-party protocol to the resulting vector.
\end{proof}

\section{From predicted messages to a capped protocol}\label{sec:compiler}

An ideal two-party protocol has $s$ directed slots. Decisions of each
side depend on its input, the shared ideal history and the ideal public
seed. Private draws use fresh kernels, and predictable dummy symbols
pad inactive slots. In a slot the sender knows the symbol law $P$ and
the receiver knows a prediction $Q$. Define the charge at symbol $m$ by
\[
                     \bigl(\log(P(m)/Q(m))\bigr)_+ .
\]
Predictions need positive mass on the support of $P$. We use finite
dyadic kernels. A finite alphabet can be padded to a power of two.

\begin{lemma}[Block simulation]\label{le:compile}
Suppose the expected total charge is at most $K_0$ on each allowed
input and the charge per symbol is at most $B\ge1$. For $N$ arbitrary
allowed inputs the parties can simulate independent ideal runs, with
local transcript reconstructions, at a worst-case cap of
\begin{equation}\label{eq:cap}
   NK_0+N+O\bigl(s((1+B)\sqrt N+\log(N+2))\bigr)
\end{equation}
bits, rounded up. With $l=1+\ceil{NB/\ceil{\sqrt N}}$, the probability
of any simulation error is at most
\begin{equation}\label{eq:simrisk}
       s\bigl(e^{-N}+lN(N+2)^{-6}\bigr)+s^2B^2/N .
\end{equation}
Posting a locally recovered Boolean vector costs a further $N$ bits.
\end{lemma}

\begin{proof}
Use independent public seeds for the ideal copies. At each slot take
the product sender and predictor laws, again denoted $P,Q$, on a
combined alphabet of size $a$. Generate $Na$ independent public pairs
$(z,u)$ uniform on that alphabet and a sufficiently fine dyadic grid
in $[0,1)$. The first index with $u<P(z)$ has symbol law $P$ given a
hit. A miss has probability $(1-1/a)^{Na}\le e^{-N}$ and is signaled.

Let $h=\ceil{\sqrt N}$. Try levels $b=0,h,\ldots,h(l-1)$. Assign
each index an independent public bit string and send successively
longer prefixes of the chosen one, up to length
$b+\ceil{6\log(N+2)}$ at level $b$. Only new bits are sent. The
receiver considers indices with $u<\min(1,2^bQ(z))$ and signals
whether a match exists. Use a fixed tie rule. Conditional on all
proposals and the chosen index, each other candidate collides with
probability at most $2^{-b}(N+2)^{-6}$. The unconditional expected
number of candidates is at most $N2^b$. Summing over levels bounds
the collision probability by $lN(N+2)^{-6}$. This order of conditioning
allows proposals before the first hit to have biased laws.

Without a miss or collision, the true index qualifies by the first
level at least $(\log(P(z)/Q(z)))_+$. This quantity is bounded by
the sum of the individual charges. Rounding the level, sending all
flags and allowing the fixed hash prefix costs
$O((1+B)\sqrt N+\log(N+2))$ extra bits per slot. The schedule, including
directions and a public abort on budget exhaustion, remains defined on
inconsistent histories.

Couple each miss to a fresh ideal draw for the analysis. Use the ideal
history up to the first discrepancy, ignoring previous auxiliary coins
in later ideal decisions. The unconditioned total of the individual
charges has mean at most $NK_0$ and variance at most $Ns^2B^2$ by
independence across copies. Chebyshev at slack $N$ gives the last
term of \eqref{eq:simrisk}. The public hashes need not identify the
decoded messages to an observer. An active player can always post the
final answers explicitly, using the additional $N$ bits.
\end{proof}

For later use the same expected charge bounds internal information
under every prior on legal pairs. At a send, condition on the
receiver input, history and public seed. The actual conditional
message law minimizes mean divergence from the sender's law over all
predictions, by the divergence chain rule. The other information
direction contributes zero at this send. Now sum the increments and
bound each log ratio by its positive part.

\section{One tree on a dense promise}\label{sec:promise}

\subsection{The distribution and a search procedure}

A tree of arity $b$ and depth $n=2^h$ has a letter in
$\mathbb Z/b\mathbb Z$ at every internal vertex on each side and a
bit at every leaf on each side. Starting at the root, take the sum
of the two current letters as child index. The answer is the XOR of
the final bits. A \emph{level} means the full array of vertices at a
given depth. For a level $j$ select the sum child at every vertex of
that level. The selected subtrees meet the condition for $\beta$ if
all their internal letters agree across the two sides and all their
leaf XORs equal $\beta$.

We use the following laws from Rao and Sinha~\cite[Figure 1]{RS}.
Under the null law $P_0$ choose $J$ uniformly from $0,\ldots,n-1$,
use common uniform arrays before $J$, and thereafter independent
uniform data, including all leaves. Under $Q_\beta$, for each $J$
separately condition this experiment on the selected-subtree condition
for $\beta$ at $J$. Let $Q$ be the fair mixture of $Q_0,Q_1$.
The number of completions is independent of the two level-$J$ arrays,
so they remain independent uniform. One can sample the selected
subtrees on one side and copy them with the prescribed leaf flip.
Unselected subtrees stay free. Either entire local tree alone is
uniform independently of $J,\beta$. Under $Q$ the answer is $\beta$.

\paragraph{Published lower bound.}
Rao and Sinha~\cite[Theorem 1.2]{RS} prove that for sufficiently large
$b,n$, protocols for this pointer function of communication at most
$\xi^3\min(b,\log n)$ have error at least $1/2-8\xi$ under $Q$,
including protocols with public and private randomness. We use
$\xi=1/128$, giving error at least $7/16$.

The \emph{mark} $j_*$ is the first unequal internal level, set to
$n$ if absent. A valid tree in either construction has a mark $<n$
with the selected-subtree condition there. Knowing the mark suffices
to recover its bit by exchanging letters at a fixed vertex there and
bits at a fixed leaf under its sum child.

\begin{lemma}[Search for the mark]\label{le:search}
At cost $O(h+\log b)$ the bit of any such valid tree can be recovered
with error $2^{-\Omega(h)}$. The protocol is capped on every input.
\end{lemma}

\begin{proof}
Use the monotone predicate that the prefix through a queried level
contains an inequality. Force the last value to be true, and give the
index $-1$ value false. Each other query uses four fresh public binary
linear fingerprints of the concatenated prefix and a reply. On
unequal strings the miss probability is $1/16$, with no false
inequality on equal strings.

On the balanced interval tree of height $h$ with unary tails of
length $8h$ attached to leaves, take $8h$ steps from the root. At
$[a,b']$ test the predicate at $a-1,b'$ to verify containment of
the threshold. Move to the parent if outside, staying at the root
if necessary. Otherwise test the midpoint to descend, or advance
down the leaf's tail. A step with accurate tests moves toward the
true tail endpoint, and conditional error per step is at most $3/16$.
Twice the depth of the last common ancestor with that endpoint minus
the current depth goes up by one on a correct step and drops by at
most one otherwise. For $T=8h$ the chance of at least $3T/8$ bad steps
is at most $(19/16)^T2^{-3T/8}$ by the conditional moment of two to
the bad-step count. This decays exponentially since $(19/16)^8<8$.
Otherwise the potential exceeds $h$ and identifies the correct leaf.
Finish by the indicated exchange, using a default if necessary.
\end{proof}

\subsection{A promise allowing exact recovery}

Take $b=h=K=2^k$, $n=2^K$ and put $d_0=n/K^4$, $b_0=n/K^2$.
Use large enough $k$ that these are integers. Define $E_K$ to consist
of all tree pairs satisfying the following three tests.
\begin{enumerate}
\item The mark is less than $n-b_0$.
\item The selected subtrees there meet the condition for a common bit.
\item Every root-to-leaf path with at most $d_0$ departures from
the local sums and at most $3d_0$ visited unequal letter pairs
takes the sum child at the mark.
\end{enumerate}
All three tests are finite. Write $f_K$ for the promised bit.

\begin{lemma}\label{le:dense}
$Q(E_K)=1-o(1)$ and $R_{3/8}(f_K)=\Omega(K)$.
\end{lemma}
\begin{proof}
Discard $J=0$, the final $b_0$ levels and a completely agreeing
level $J$ in the remaining range, losing at most
$(1+b_0)/n+K^{-K}$. Now $j_*=J$. Encode a path by its offsets from
the sums at its own visited vertices. There are at most
$(d_0+1)(enK/d_0)^{d_0}$ offset strings with at most $d_0$ nonzero
entries, by the binomial coefficient bound. For a fixed string wrong
at $J$ the next $b_0$ visited pairs are fresh uniform pairs inside
one unselected subtree. The path may adapt to previously read pairs,
but has never visited the next vertex. A union bound over agreement
positions and strings gives failure probability at most
\[
 (d_0+1)(enK/d_0)^{d_0}\,2^{b_0}K^{-(b_0-3d_0)}=o(1).
\]
Its log is $-b_0\log K+O(b_0+d_0\log K)$. Extending a capped
promise protocol arbitrarily adds at most the discarded mass to its
average error under $Q$. Since $3/8+o(1)<7/16$, the published
bound gives the result. Alternatively amplify the pointwise
promise protocol by a constant to error below $1/10$, then extend it.
Theorem~\ref{th:depth} below gives the same lower bound since
information is at most twice the amplified depth.
\end{proof}

\begin{lemma}[Exact ideal protocol]\label{le:ideal}
On $E_K$ there is a finite zero-error ideal protocol whose expected
charge is $O(\log K)$ on every input.
\end{lemma}
\begin{proof}
First compare two strings of length $a>0$ exactly. For at most $a$
rounds compare fresh public parity fingerprints, stopping on a
difference. Bob predicts Alice's bit by his own, and Alice predicts
Bob's reply as agreement. Each allocates probability
$2^{-2\ceil{\log(i+1)}}$ to the opposite prediction at round $i$.
The matching charges have bounded sum. A first mismatch costs
$4\ceil{\log(i+1)}$ with probability at most $2^{1-i}$. On survival
Alice sends her string, predicted by half mass on Bob's string plus
half uniform. This costs at most one on equality and at most $a+1$
on inequality, the latter event reaching this stage with probability
$2^{-a}$. Bob sends the verdict for one more bit. Empty strings
agree. The mean charge is bounded uniformly in $a$. Binary search
using these exact comparisons and the final exchange at the mark
therefore has mean charge $O(K)$ on each invocation. Call this
procedure recovery.

Start a path. At each vertex audit with fresh public probability
$p_0=K^{-2}$. On audit Alice sends her letter and Bob an agreement
bit. A mismatch interrupts the path and invokes recovery. Agreement
takes the sum child. Off audit each side independently replaces its
letter with probability $\eta=K^{-8}$ by a uniform letter and sends
the resulting symbol. Take the sum of the two messages.
At path completion each side signals whether more than $d_0/2$ of
its sent letters differed from its actual letters. Recover if either
signal fires or if more than $2d_0$ pairs of sent letters differ,
counting successful audits as equal. Otherwise exchange the reached
leaf bits. In the last case at most $d_0$ departures occurred and
at most $3d_0$ visited letter pairs were unequal. The third promise
test forces the correct choice at the mark. The second test now
guarantees the bit even after later departures.

There are no disagreements before the mark or below its correctly
selected child. An interruption requires an audit or a replacement
at the mark and hence has probability at most $p_0+2\eta$. If
$D_{\ne}$ counts visited disagreements, including an interruption,
then $p_0\E D_{\ne}\le p_0+2\eta$ by conditioning just before each
audit. The probability of private excess is at most $4n\eta/d_0$ by
Markov. Public excess without private excess requires at least $d_0$
successive unequal visits escaping audits, with probability at most
$(1-p_0)^{d_0}$ by successive conditioning. The expected recovery
charge is bounded by
\[
 O(K)\bigl(p_0+2\eta+4n\eta/d_0+(1-p_0)^{d_0}\bigr)=O(1).
\]
Off audit predict each message by the same noisy law centered on
the receiver's letter. Matching letters cost zero and unequal
letters cost at most $9\log K$ per direction. On audit predict
Alice's letter by mixing the receiver's point mass with uniform of
weight $2^{-2K}$, and the reply by agreement with error weight
$2^{-2K}$. All matching audits together cost at most
$-2n\log(1-2^{-2K})=O(1)$. An interruption costs $O(K)$ in audit
charges. Signals and leaf bits cost at most four with uniform
predictions. This proves the bound. Each private change count can
be recovered from the local input and the ideal messages.
\end{proof}

\subsection{The finite onset and public reporting}\label{sec:onset}

Define $F_k$ by \eqref{eq:selector} with $E_K,f_K$, $c=K$,
$\delta=1/24$ and $t=\ceil{100m^3L/\delta^2}$. These choices
precede the choice of $N$. If the one-copy cost is at most $K$,
Theorem~\ref{th:selector} and Lemma~\ref{le:dense} give the lower
bound, since $1/3+1/24=3/8$. Above $K$ it is immediate. One
validity bit and Lemma~\ref{le:search} give the matching upper bound.

For finite $N$, truncate each recovery comparison at
$A=\ceil{4\log(N+2)}$ fingerprint rounds. If $a>A$, declare equality
on survival. Otherwise retain the exact fallback. The additional
error per invocation is at most $(N+2)^{-4}$ conditionally on the
past. Run a fixed length binary search with total defaults even on
wrong diagnoses. The comparison charge stays bounded on every pair
of strings, so the expected charge bound survives the truncation.
The recovery trigger itself is unchanged. For arbitrary legal inputs
the whole ideal vector error is $O(NK(N+2)^{-4})$ by a union bound.
For the padded schedule we have
\[
 s=O(2^K+K\log(N+2)),\qquad B=O(K+\log(N+2)),\qquad
 K_0=O(\log K).
\]
Indeed a long fallback is now absent and a retained one has at most
$A$ bits. Search and path slots may be placed consecutively, with
an interrupted path idle until recovery.

A helper first posts $N$ validity bits. Substitute fixed legal pairs
in invalid positions. Apply Lemma~\ref{le:compile} only to the
resulting valid vector. Finally an active player overwrites the
invalid outputs with zero and posts the $N$-bit answer, or the
public tree uses a default on abort. Thus the public cost is
\[
 \underbrace{N}_{\text{validity}}+
 \underbrace{NK_0+N+O(s((1+B)\sqrt N+\log(N+2)))}_{\text{simulation cap}}+
 \underbrace{N}_{\text{answers}} .
\]
For $N\ge2^{4K}$, $2^K\le N^{1/4}$ and $K\le(\log N)/4$.
The overhead term is $o(N)$ and \eqref{eq:simrisk} is $o(1)$
uniformly. This proves the upper bound of Theorem~\ref{th:nof},
including the asserted onset.

\section{The converse at the amortized scale}\label{sec:converse}

\begin{lemma}[A root restriction]\label{le:root}
For large $b$ put $s=\floor{\tfrac12\log b}-1$ and $m'=2^s$.
There are separate local encodings of two binary strings $x,y$ of
length $s$ as trees of arity $b$ whose marked bit is
$\IP(x,y)=\sum_j x_j y_j\bmod 2$. Every wrong root child has all
internal labels unequal. For $b=K$ and depth $2^K$ this full
rectangle is contained in $E_K$.
\end{lemma}
\begin{proof}
Use root letters $\operatorname{int}(x)$ and
$m'(1+\operatorname{int}(y))$. These are unequal and the sums are
distinct without wraparound, as $4(m')^2\le b$. In the child indexed
by $(x',y')$, Alice puts internal letters zero if $x=x'$ and one
otherwise. Bob puts zero if $y=y'$ and two otherwise. The two leaf
labels throughout that child are $\IP(x',y')$ and zero. Use letters
one and two and arbitrary leaves in unnamed children. The correct
child has matching labels, while a path through a wrong child has
$n$ disagreements including the root, exceeding $3d_0$ in $E_K$.
\end{proof}

A cylinder intersection on $h$ input vectors is an event whose
indicator is a product of $h$ indicators, the $i$th independent of
the $i$th argument as a function. Every deterministic NOF leaf has
this form by grouping path constraints according to the speaker.

\begin{lemma}[Cylinder correlation]\label{le:cyl}
For uniform independent vectors $x_i\in\F_q^r$, $q$ prime,
$h\ge2$, and any cylinder intersection $H$, each nontrivial
additive character $\chi$ satisfies
\[
 \left|\E\ind_H(x)\chi\left(\sum_{j=1}^r\prod_{i=1}^h x_{ij}\right)\right|
 \le \rho(q,h,r):=\bigl(1-(1-1/q)^{h-1}\bigr)^{r/2^{h-1}} .
\]
\end{lemma}
\begin{proof}
Average first in $x_1$, then apply Cauchy--Schwarz over the other
vectors, dropping the indicator missing $x_1$. Expanding the square
duplicates $x_1$ independently, conjugating the character in the
second copy. Repeat for $x_2,\ldots,x_{h-1}$. At step $i$ all
copies of the $i$th indicator are bounded by one and independent of
the variable averaged inside the square. The $2^{h-1}$-st power is
now bounded by the average with only indicators missing $x_h$, and
character argument
\[
              \sum_{j=1}^r x_{hj}
                   \prod_{i<h}(x_{ij}^{(0)}-x_{ij}^{(1)}).
\]
Averaging in $x_h$ kills every term unless the product vanishes at
each position. The differences are independent uniform, giving
survival probability $(1-(1-1/q)^{h-1})^r$.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:nof}]
Put $s_0=\floor{\tfrac12\log K}-1$. Each selector alphabet has size
at least $2^{s_0}$, so choose a surjection $z_a:[M]\to\{0,1\}^{s_0}$
and a fixed section. On independent strings $u,v,z_1^*,\ldots,z_d^*$
of length $s_0$ encode $z_a^*$ by its section as $j_a$. Put the
Alice tree for $u$ in every cell of $\mathbf x$. At index $i$ put
in $\mathbf y$ the Bob tree for
\[
                  v\odot z_1(i_1)\odot\cdots\odot z_d(i_d),
\]
where $\odot$ denotes coordinatewise multiplication. This entire
array depends only on $v$, since $i$ ranges over fixed table indices.
Thus each forehead is encoded from its own input alone. All cells
are valid by Lemma~\ref{le:root}. The chosen answer is the binary
$p$-party generalized inner product on the $p$ strings.

Use uniform independent strings in each of the $N$ copies. Write
$\rho_p=(1-2^{1-p})^{1/2^{p-1}}<1$. At a deterministic public-output
leaf the claimed answer word is fixed. For any subset of $j$ blocks
its parity agreement sign has expectation over that leaf, weighted
by the leaf probability, of absolute value at most $\rho_p^{s_0j}$.
Indeed fix the outside blocks and apply Lemma~\ref{le:cyl} to the
concatenated strings. Summing over leaves of a depth-$C$ tree bounds
the unconditional correlation by $\min(1,2^C\rho_p^{s_0j})$.

Expand the indicator of simultaneous correctness as the product of
one plus each agreement sign, divided by $2^N$. Split the subsets
at size $N/4$ and restore the coins to get
\begin{align}
 \Pr[\text{all correct}]
 &\le 2^{-N}\sum_{j<N/4}\binom Nj+2^C\rho_p^{s_0N/4} \notag\\
 &\le (2^{1/4}\cdot 3/4)^N+2^C\rho_p^{s_0N/4}.\label{eq:sd}
\end{align}
The last inequality uses the moment of $2^{-X}$ for
$X\sim{\rm Bin}(N,1/2)$. If $C\le s_0N\log(1/\rho_p)/8$, both
terms decay exponentially. For any fixed error below one, a
pointwise protocol must beat this estimate for large $N$. Together
with Section~\ref{sec:onset} this proves the theorem. Posting a
private vector costs at most $N$ extra bits, absorbed for large $k$.
\end{proof}

\section{Lifting arbitrary interaction through one gadget}\label{sec:lift}

We next give a simulation that needs no array of legal pairs. A
\emph{policy} is the table of a group's responses at all its nodes
in a fixed public binary tree, including off-path nodes. The two
groups are called Alice and Bob. Their policies may be correlated.

\subsection{Forced plays}

In a tree of depth $C$ with $L$ leaves, let $U_\beta(A)$ be the
leaf reached by Alice policy $A$ against a prescribed Bob plan
$\beta$, and $V_\alpha(B)$ the reverse experiment. For independent
random plans $\alpha,\beta$ let $a_l,b_l$ be the probabilities of
agreeing with all respective moves on the path to leaf $l$.
Then
\begin{equation}\label{eq:cover}
        \max_{\alpha\perp\beta}\min_l a_l b_l=1/L .
\end{equation}
The products sum to one by playing the plans against each other.
Independently choose each child with probability proportional to
its descendant leaf count to attain equality, including early stops.

\begin{lemma}[Forced plays and conditional independence]\label{le:force}
Let $S$ be any finite record. Given $S$ let $P,Q$ be the leaf laws
of the actual policy pair and of independent draws from its two
conditional marginals. The plans are independent of the data. Then
\[
 \E_{\alpha,\beta} I(U_\beta(A);V_\alpha(B)\mid S)
   \ \ge\ \E_S\sum_l a_l b_l\,d(P_l,Q_l),
 \qquad d(x,y)=x\log(x/y)-(x-y)/\ln 2 .
\]
In particular, given a family $(A_z)_z$ and a common $B$ on the same
probability space, some fixed list of at most
$u=\ceil{CL/\gamma^2}$ probes $U_\beta(A_z)$ has joint record $S$
such that $\E_S\TV(P_{z,S},Q_{z,S})\le\gamma$ for every $z$.
\end{lemma}
\begin{proof}
Use $d(0,y)=y/\ln 2$ and $d(x,0)=+\infty$ for $x>0$.
At a fixed record and fixed plans the mutual information is a sum
of nonnegative $d$ terms comparing the joint law of the forced
leaves with the product law. The linear corrections sum to zero.
At the diagonal pair $(l,l)$ the two masses are exactly $P_l,Q_l$
when both plans agree along the path, and both zero otherwise.
Keep only the diagonal and average. Nonnegativity would fail for
the uncorrected logarithmic terms.

For the plans attaining \eqref{eq:cover} the lower bound is
$\E_S\KL(P\Vert Q)/L$. Start with the empty record. If some $z$
fails the TV test, Pinsker and Jensen show that for some fixed
$\beta$, adjoining $U_\beta(A_z)$ decreases
$\E_\alpha H(V_\alpha(B)\mid S)$ by more than $\gamma^2/L$. The
decrease is the average conditional mutual information just
estimated. The initial entropy is at most $C$. This proves the
probe bound. The choices use the joint law alone and are independent
of the realized hidden data.
\end{proof}

Exponential probe counts can be necessary for this particular
record. Let $A$ hold $m=2^b$ independent fair bits, and $B$ send
a uniform index among the ones, choosing a uniform index if there
are none. Alice returns the indexed bit. Its true mean is $1-2^{-m}$.
A fixed Bob plan reads only one bit. After revealing $s$ distinct
bits and resampling policies independently given the record, the
mean is at most $1/2+s/(2m)$, since unprobed bits are fair and the
index is marginally uniform. This limits this form of decoupling.

\subsection{A cylinder criterion}

Let the foreheads be $z,x_1,\ldots,x_h$. Bob misses $z$ and all other
players form Alice's group. Let $g$ be surjective and $\nu$ a law
on $x$ giving positive mass to each fiber. Write $\nu_v=\nu(\cdot
\mid g=v)$. Suppose
\begin{equation}\label{eq:mix}
       |\nu_v(H)-\nu(H)|\le\eta
       \quad\text{for every cylinder intersection }H
       \text{ on the }h\text{ variables and every }v .
\end{equation}

\begin{theorem}[Transcript simulation]\label{th:sim}
For any randomized NOF protocol of depth $C$ with at most $L$ leaves
per seed, two parties given $z,v$ can simulate the public transcript
and answer under $x\sim\nu_v$ with TV error at most
\[
        \gamma+L^{u+1}\eta\le\gamma+2^{C(u+1)}\eta,
                  \qquad u=\ceil{CL/\gamma^2}.
\]
The bound holds on each $z,v$ with the same cap and the same speaking
tree after merging Alice's group. It applies also to promises.
\end{theorem}
\begin{proof}
Fix the coins. Under $\nu_v$ apply Lemma~\ref{le:force} to the
policies $A_z(x)$ and $B(x)$, obtaining a fixed record function
$S_v(x)$ for each $v$. At any fixed $z$, a forced response path is
a cylinder intersection by grouping Alice's constraints by speaker.
The conjunction of all probe paths and the Alice constraints along
one actual path is another such intersection.

Draw $x'\sim\nu$ publicly. Alice plays her group on $z,x'$. Bob
knows $v$ and computes $S_v(x')$. He samples one policy $B$ from
its conditional law under $\nu_v$ given this record, with fixed
defaults at zero mass. He reuses it throughout the play. Alice
needs neither $v$ nor the list. With $x'\sim\nu_v$ the conditional
law would be exactly the product of the two marginals, within
$\gamma$ in mean leaf TV of the true process. To change the drawing
law, for each record value and each leaf use \eqref{eq:mix} on the
conjunction just described. Its probability is multiplied by the
conditional probability in $[0,1]$ of Bob's part of that path, the
same under both drawing laws. Sum over at most $L^{u+1}$ terms.
Average over the original tapes. The transcript being simulated
excludes the auxiliary coins. If analyzing a designated final
private bit one can include it as a final node, increasing analysis
depth by one.
\end{proof}

There is also a deterministic endpoint. If the alphabet of $z$ is
$\mathcal Z$ and $2^{|\mathcal Z|(2^C-1)}\eta<1$, the entire collection
of Alice tables has an atom of mass at least
$2^{-|\mathcal Z|(2^C-1)}$. Its event is a cylinder intersection,
so \eqref{eq:mix} makes it meet each fiber. Use that common table
and let Bob pick a representative of the atom on his fiber. Every
resulting play is genuine, giving deterministic descent for exact
solutions under this stronger assumption.

\begin{proof}[Proof of Theorem~\ref{th:field}]
Take $\nu$ uniform. Character inversion and Lemma~\ref{le:cyl}
give $|\nu(H,g=v)-\nu(H)/q|\le\rho(q,h,r)$, also for the entire
space. Hence \eqref{eq:mix} holds with
$\eta=2\rho/(1/q-\rho)$ when $\rho<1/q$. Since
$\rho\le((h-1)/q)^{r/2^{h-1}}$, a sufficient condition for TV
loss at most $2\gamma$, for $q>h-1$ and $0<\gamma<1$, is
\begin{equation}\label{eq:length}
 r\ge
 \frac{2^{h-1}\bigl(C(u+1)+\log(4q/\gamma)\bigr)}
      {\log(q/(h-1))}.
\end{equation}
Indeed $\rho\le\gamma 2^{-C(u+1)}/(4q)$ then gives the desired
estimate. With $\gamma=1/12$ and $L\le2^C$, the term $C(u+1)$ is
$O(C^2 2^C)$ for $C\ge1$. Thus $r\ge\lambda q/\log q$ suffices up
to $C=\log q-3\log\log q-O_{h,\lambda}(1)$ for large $q$. Below
this threshold descending adds at most $1/6$ to error. Above it,
sending $z$ and the answer costs at most $\ceil{\log q}+1$, proving
both the additive and the constant-factor lower comparison.
Conversely one player seeing $z$ can run the two-party protocol
with Bob, who sees all of $x$. Constant repetition of public-answer
protocols gives the common-error statement. For sufficiently large
constant times $q\log q$ in \eqref{eq:length}, the simulation reaches
even the trivial two-party cap, removing the additive loss at the
changed error.
\end{proof}

\part{Two-party bounds at every large block length}

\section{Information at limited depth}\label{sec:cuts}

In the pointer experiment of Section~\ref{sec:promise} write $X,Y$
for the two entire local trees, $n=2^h$ and $b\ge h$. Write $T$ for
the original transcript, $Z$ for the public seed and $I=\IC_Q(T)$.
The difficulty is that the next message can select the very child
of which a previous message disclosed information. We control
selection before each send and charge its effect to that send's
information increment.

\begin{theorem}[Exponential depth bound]\label{th:depth}
For sufficiently large $h$, every protocol with the answer in the
transcript, average error at most $1/5$ under $Q$ and depth
$D\le2^{c_* h}$ has $I\ge c_0 h$ for an absolute $c_0>0$.
One may take $c_*=2^{-18}$ for $b\ge h$ and $c_*=1/16$ for
$b\ge 2^{12}h$. Independent private tapes are allowed.
\end{theorem}

\begin{lemma}[A quantitative polynomial-depth bound]\label{le:poly}
At $b=h^{10}$ and $D\le h^3$, if the average error is $e$, then
for sufficiently large $h$
\[
 I\ge(1-2e-8/h^2-2^{1-h})(h-26\log h-4)-2.
\]
\end{lemma}

\subsection{Stopping the null process}

Fix $Z$, $J=j$ and the common earlier levels $w$. In this subsection
all laws and informations are conditional on these values. Under
$P_0$ the suffixes are independent uniform. Let $a,c$ be the entire
critical arrays $X_j,Y_j$, and $U,V$ the vectors of child subtrees
below them, one coordinate per vertex-child pair. For $S=S(a,c)$
select the sum child at each vertex. Planting $\beta$ identifies
$U_S$ and $V_S$ up to the leaf flip.

At an original prefix $u$, private-tape consistency gives a likelihood
$\alpha_u(x)\gamma_u(y)$, as constraints on the two private tapes
are separate. Put $A_u=\E_{P_0}\alpha_u$, $B_u=\E_{P_0}\gamma_u$.
The original null posterior has independent sides with densities
$\alpha_u/A_u$ and $\gamma_u/B_u$. Let $d_X(u),d_Y(u)$ be the
two critical-array variations from uniform. Assign defaults at
impossible prefixes. A public stop occurs when either variation
reaches $\tau$, checked after each bit including the last.

For the exponential bound set $\tau=h^{-2}$ and
$L=\floor{2^{-16}h}$. Also test after each send whether the sender's
original log density on its actual input exceeds $L$. This local
flag is an analytic test with $j,w,Z$ fixed. Only the sender's
original density can change. Record the original prefix and the
flags up to the first stop or terminal, giving a record $R$.
Record the flag even on a simultaneous public hit. Let $R_X,R_Y$
be the versions using just the indicated side's private flags,
always retaining both public tests. These auxiliary processes
never recompute the scores from the stopped posterior.

\begin{lemma}[One-sided comparison]\label{le:remove}
For $D\ge1$ let $B=L+2\log(2D)+3$. Under $P_0$,
\begin{align}
 I(X;R_X),\ I(Y;R_Y)&\le B,\label{eq:budget}\\
 I(U_S;R\mid a,c),\ I(V_S;R\mid a,c)&\le(1/b+\tau)B .
 \label{eq:subset}
\end{align}
With all private flags omitted, \eqref{eq:subset} holds with $B=D$
for every threshold $\tau>0$.
\end{lemma}
\begin{proof}
At a leaf of $R_X$ the posterior density of the observed $X$ is the
original density at its prefix divided by the conditional probability
of the required $X$ flag pattern given that prefix. Just before the
last bit the original density was at most $2^L$. A last $Y$ bit
leaves it unchanged. An $X$ bit multiplies it by at most the reciprocal
of its original null conditional probability, by factorization.
Along the full original path the chance any observed bit has
conditional probability below $2^{-v}$ is at most $2D\,2^{-v}$.
Integrating the tail bounds the mean log increment by $\log(2D)+2$.

For the flag penalty let $p_r$ be a stopped leaf probability and
$q_r$ the original weight of its prefix. At any given positive depth
there are at most two candidate patterns per prefix, no previous
flag and either value of the final flag. Consequently
$\sum_r q_r\le 2D$. Jensen gives
$\sum_r p_r\log(q_r/p_r)\le\log(2D)$. This proves
\eqref{eq:budget}, including paths stopped by a rare bit.

To bound the projected information, first fix $a,c$. Expand by
successive messages, padding stopped histories and grouping each
bit with its sender's flag. At every history the local input and
private-tape pairs remain independent across sides under the null
law. Only $X$ sends contribute to information about $U_S$. Erase
the $Y$ flag checks. Each live $X$-send history injects into an
$R_X$ history, since all preceding erased flags were negative.
The conditional law on the $X$ side and its next kernel are
unchanged. The probability of the original history is the probability
of the erased history multiplied by a $Y$ survival factor at most
one. Nonnegativity of each conditional information increment gives
\begin{equation}\label{eq:removal}
          I(U_S;R\mid a,c)\le I(U_S;R_X\mid a,c).
\end{equation}

Consider now a live history $v$ just before an $X$ send in $R_X$,
and condition on $a$. There have been no $Y$ flags, so the law
of $c$ is its original posterior at that prefix, within $\tau$ of
uniform. The pair $(U,M)$, where $M$ is this send with its flag,
is independent of $c$ at that conditioning. For each specified
$c$ the projected increment lies between zero and
$I(U;M\mid v,a)$. Replacing the weights of $c$ by uniform weights
therefore adds at most $\tau I(U;M\mid v,a)$ to an upper bound.
Summing with the original history weights costs at most
$\tau I(U;R_X\mid a)$.

For the uniform part take one independent uniform array $c'$
throughout the summation. At fixed $a,c'$ the chain rule recombines
the increments into $I(U_{S(a,c')};R_X\mid a)$, with the actual
$c$ averaged out. Again the $Y$ sends contribute zero. Only now use
initial independence of the child subtrees. In any fixed ordering,
for each subset $S'$ and fixed $a$,
\[
 I(U_{S'};R_X\mid a)
 \le\sum_{i\in S'} I(U_i;R_X\mid a,U_{<i}).
\]
Indeed adding omitted previous coordinates preserves the prior
entropy and reduces the conditional entropy. Each child is selected
by $c'$ with probability $1/b$. Averaging over $a,c'$ and using
$I(U;R_X\mid a)\le I(X;R_X)$ proves \eqref{eq:subset}.
This use of independence after summing avoids any independence
assumption on a posterior inside the tree. Exchange the sides for
$V$. With only public stops the same proof uses the entropy bound
$D$ for the cut.
\end{proof}

\begin{lemma}[Observation of one entire input]\label{le:tv}
For either $\beta$, changing $P_0$ to $Q_\beta$ changes the law of
$(X,R)$, or of $(Y,R)$, in TV by at most
\[
                      \Delta=2\sqrt{(1/b+\tau)B}.
\]
\end{lemma}
\begin{proof}
Retain $a,c$ as well. At a fixed record and these arrays let $f,g$
be the null posterior densities on the selected subtrees with
respect to uniform, absorbing the flip in $g$. The two sides
still factor. Conditional on $a,c$, planting multiplies input
probabilities by the size of the selected alphabet times the
indicator of the required match. After retaining $X,R$, the resulting
likelihood ratio is $g(U_S)$ by averaging over the opposite side.
The negative deficit integrated at this record is at most
\[
        \int f(1-g)_+\le\int (1-g)_++\int(f-1)_+ .
\]
These are the two marginal variations. Average over null records
and arrays, and apply Pinsker, Jensen and \eqref{eq:subset}.
The other observation is symmetric.
\end{proof}

\subsection{Charging the flags to the original transcript}

At an $X$ flag the large density splits, for the actual prefix, as
\begin{equation}\label{eq:split}
 \frac{\alpha_u(x)}{A_u}
 =\frac{Q_\beta(u\mid x,y)}{Q_\beta(u\mid y)}
  \frac{Q_\beta(u\mid y)}{P_0(u\mid y)} .
\end{equation}
All probabilities are for the original, unmodified tree at fixed
$j,w,Z$. This follows by cancelling $\gamma_u(y)$. For each $y$,
the first prefixes where the second ratio exceeds $2^{L/2}$ are
a prefix-free cut of null probability at most $2^{-L/2}$. Occurrence
by the stop is measurable from $Y,R$. Lemma~\ref{le:tv} bounds
its planted probability by $2^{-L/2}+\Delta$.

For the first ratio compare the true joint law of $X,Y,T$ with the
law retaining $X,Y$ and redrawing the original $T$ given only $Y$
at the fixed parameters. For each $x,y$ the first-prefix argument
bounds the probability under this latter law of any first ratio
above $2^{L/2}$ by $2^{-L/2}$. Binary data processing gives true
probability at most $2(I_{Q_\beta}(X;T\mid Y)+1)/L$, since
$\KL({\rm Ber}(p)\Vert{\rm Ber}(q))\ge p\log(1/q)-1$.
The same estimates apply for a $Y$ flag.

Now average over $J,w,\beta,Z$. The sum of the two averaged
conditional informations is at most $I$ by the chain rule, since
given the inputs and public tape the original transcript is
independent of the latent parameters. The total private-stop
probability under $Q$ is therefore at most
\[
                2\Delta+2^{1-L/2}+2(I+2)/L .
\]
Under $P_0$ with an independent fair $\beta$, the signed correctness
of the answer times the indicator of no stop has mean zero, where
a score or flag at the terminal also counts as a stop. This bounded
variable has planted mean at most $2\Delta$ by Lemma~\ref{le:tv}.
On stops use the bound one. Thus the probability of a public hit
somewhere on the \emph{original} path is at least
\begin{equation}\label{eq:hit}
                1-2e-4\Delta-2^{1-L/2}-2(I+2)/L .
\end{equation}
Here $e$ is the original average error. Without private flags the
lower bound is simply $1-2e-2\Delta$.

\subsection{Finding the hidden level from one side}

For an original prefix $u$ and public seed use the unrestricted
uniform local tree law $\lambda$. Define the density
$r_u=\alpha_u/\E_\lambda\alpha_u$, omitting zero-weight prefixes.
Given the local past, its conditional level law coincides with the
original null posterior used for $d_X$ at every possible true
prefix. Count the internal levels where this conditional variation
from uniform reaches $\tau$, obtaining $B_u(x)$. Then
\begin{equation}\label{eq:tilt}
 \E_\lambda\sqrt{r_u(X)}\exp\bigl(\tau^2 B_u(X)/2\bigr)\le1 .
\end{equation}
To see this, factor the likelihood into conditional level
increments, including a final leaf increment without penalty.
The conditional expectation of a square-root increment is the
affinity $\sum_i\sqrt{p_iq_i}$, at most $\sqrt{1-d^2}$ for TV
distance $d$ by Cauchy--Schwarz on the sum and difference of the
square roots. The score is known given the earlier levels. On a
counted level this affinity is at most $\exp(-\tau^2/2)$, and
iteration gives \eqref{eq:tilt}. A zero likelihood contributes zero.

Under $Q$ the local input $X$ is uniform and the chance of reaching
$u$ given $X=x,Z$ is at most $\alpha_u(x)\le\sqrt{r_u(x)}$.
Take
\[
 r_*=\ceil{2(D+h+2)/\tau^2},\qquad
 Q_*=(D+1)r_*.
\]
By \eqref{eq:tilt} the probability of reaching any prefix with at
least $r_*$ counted levels is at most
$2^{D+1}\exp(-\tau^2r_*/2)\le2^{-h}$ per side. Union the lists
along the actual path, returning the empty list on overflow. They
have size at most $Q_*$ and are computable from the respective
input, $Z,T$, without $J$. If $s_X,s_Y$ are their chances of
containing $J$, their sum is at least the public hit probability
minus $2^{1-h}$. By the entropy bound for a list,
\begin{equation}\label{eq:listFano}
                  I\ge(s_X+s_Y)(h-\log Q_*)-2 .
\end{equation}
Indeed $J$ is uniform given $X,Z$ and
$I(Y;T\mid X,Z)\ge I(J;T\mid X,Z)$. Condition the remaining
entropy of $J$ on the success bit, using $\log Q_*$ on success and
$h$ otherwise. Apply the same argument on the other side.

\begin{proof}[Proof of Theorem~\ref{th:depth} and Lemma~\ref{le:poly}]
For the exponential bound,
$B/h\le 2^{-16}+2c_*+o(1)$. For both pairs of assumptions on $b$
and $c_*$ this gives $4\Delta\le1/8$ eventually. Also
$\log Q_*\le2\log(D+h+2)+4\log h+3<h/3$ eventually.
If $I<L/32$, \eqref{eq:hit} gives $s_X+s_Y>1/3$ for large $h$,
contradicting \eqref{eq:listFano}. This proves the first assertion,
for example with $c_0=2^{-22}$. Depth zero has error $1/2$.

For the polynomial bound use public stops alone with
$\tau=h^{-10}$, $b=h^{10}$ and $B=D\le h^3$. Thus
$\Delta\le 2\sqrt{2D/h^{10}}\le4/h^2$ and $Q_*\le16h^{26}$.
Use the public-only hit estimate and \eqref{eq:listFano}. If the
claimed right side is negative the assertion is automatic.
\end{proof}

\subsection{Without a depth cap}

We give the exponential simulation argument for completeness,
following the information-complexity approach of Braverman~\cite{Bra}.
The extra precision below lets us use Theorem~\ref{th:depth}
as an alternative to the published single-tree communication bound.

\begin{lemma}\label{le:unbounded}
For $b\ge h$ and large $h$, an arbitrary finite protocol with
average error at most $1/6$ under the pointer law $Q$ has
$\IC_Q(T)=\Omega(\log h)$.
\end{lemma}
\begin{proof}
In fact for any prior a public-answer protocol of information $I_0$
can be simulated to additional average error below $1/100$ in
$2^{O(I_0+1)}$ bits. At each public seed write the conditional
leaf probabilities as $A_x(t)B_y(t)$ by tape factorization, and put
$A'_y=\E[A_X\mid y]$, $B'_x=\E[B_Y\mid x]$. On the true sample
the logs of $A_x/A'_y$ and $B_y/B'_x$ have means summing to $I_0$.
Each has negative tail at level $v$ bounded by $2^{-v}$ by the
likelihood ratio identity, hence expected negative part at most
two. For $l=\ceil{1000(I_0+4)}$, the chance that either log exceeds
$l$ is at most $1/1000$ by Markov on the sum of positive parts.

For $d$ possible leaves take $20d$ independent uniform public
proposals $(t,u,v)$ on the leaf set times the unit square.
Alice lists indices satisfying $u<A_x(t)$ and $v<2^l B'_x(t)$.
Bob uses $v<B_y(t)$ and $u<2^l A'_y(t)$. Equivalently the public
thresholds sample a finite partition using all the finitely many
cut points. The first simultaneous hit samples the normalized
weights
\[
          \min(A_x,2^l A'_y)\min(B_y,2^l B'_x).
\]
The removed mass, which bounds normalized TV loss, has mean at
most $1/1000$. Except with probability $1/500$ at least half the
mass survives, and then the miss probability is at most $e^{-10}$.
Each list has expected size at most $20\cdot2^l$ since, for example,
$\sum_t A_x(t)B'_x(t)=1$. Cap each list at $2^{l+16}$, signaling
overflow. With fresh independent public hashes of proposal indices
of length $2l+50$, Alice sends her ordered hashes and Bob reports
the earliest matching position in Alice's list, or failure. Include
the answer explicitly. The overflow and cross-collision probabilities
sum to at most $40/2^{16}+2^{-18}$. These estimates give the asserted
error and cap, with defaults off support.

Applied to the tree, the new error is less than $1/5$. The published
lower bound gives communication $\Omega(h)$. Equivalently, a smaller
depth would meet Theorem~\ref{th:depth} and violate its information
bound. Hence $2^{O(I_0+1)}=\Omega(h)$ as required.
\end{proof}

\section{A total function with a short block protocol}\label{sec:total}

For the rest of the two-party construction $k$ is a large power
of two. Take $k$ trees of arity $b=k^{10}$ and depth $n=2^k$.
In this section set $\delta=2^{-32k}$. A \emph{raw pass} starts
at the root and uses the audit and noisy steps of
Lemma~\ref{le:ideal}, now with both audit probability and private
replacement probability $1/k$. It interrupts on the first audited
disagreement. On completion it returns the leaf XOR, without any
excess tests or recovery.

A tree pair is legal when it has a mark, the selected-subtree
condition holds at the mark for one common bit, and the unconditional
probability that a raw pass completes with a wrong bit is at most
$\delta$. This last test is a finite rational computation on a
fixed pair, counting an interruption as no wrong completion.
Let $\mathcal S$ be the product of the $k$ legal sets, $X,Y$ the
two base names (tuples of trees), and $a(X,Y)\in\{0,1\}^k$ the
word of marked bits on $\mathcal S$.

\begin{lemma}\label{le:density}
Under the product of $k$ independent pointer laws $Q$,
$\Pr[(X,Y)\notin\mathcal S]=o(1)$.
\end{lemma}
\begin{proof}
For each tree discard an entirely agreeing witness level and the
last $k^3$ levels. If a completed path is wrong it must have
departed at the witness. Beyond that departure at least $k^3$
unread internal levels in one free subtree remain. Conditional on
the past, each fresh pair is unequal and audited with probability
$(1-1/b)/k\ge 1/(2k)$. The mean probability of a wrong completion
on the retained event, before conditioning on legality, is at most
$e^{-k^2/2}$. Markov and a union bound give the upper estimate
\[
               k\bigl(1/b+k^3/2^k+2^{32k}e^{-k^2/2}\bigr)=o(1).
\]
\end{proof}

Attach to each input a table indexed by $\{0,1\}^k$ with entries in
$\mathcal G=\F_2^{\mathcal S}$. For each legal pair $(x,y)$ let
$e_{xy}$ denote its unit vector. With arbitrary tables $U,V$ define
\begin{equation}\label{eq:lookup}
 G_k((x,U),(y,V))=
 \begin{cases}
 \ind\{U_{a(x,y)}+V_{a(x,y)}=e_{xy}\}&(x,y)\in\mathcal S,\\
 0&\text{otherwise}.
 \end{cases}
\end{equation}
There is no promise on the inputs. An invalid base pair must be
handled cheaply even when all table entries are chosen adversarially.

\subsection{A test valid at any proposed address}

View each table entry as a binary matrix on the entire rectangle of
base names by extending it by zero outside $\mathcal S$. At any
proposed address $a'$ test the residual
$M=U_{a'}+V_{a'}+e_{xy}$, where the last term is the singleton
on the full rectangle even for invalid names. A rank-$d$ residual
is detected by independent uniform binary vectors $r,s$ with
\[
                   \Pr[r^\top M s=1]=(1-2^{-d})/2 .
\]
Indeed $Ms$ vanishes with probability $2^{-d}$, and otherwise the
last parity is fair. The two local matrix parities and the bits
$r_x,s_y$ suffice to evaluate the test publicly. A nonzero residual
survives $128k$ fresh tests with probability at most
$(3/4)^{128k}<\delta$. On invalid names it is always nonzero. On
valid names the correct address gives exactly the desired equality.
In particular Lemma~\ref{le:search} on all $k$ trees followed by
this test gives $R_{1/3}(G_k)=O(k^2)$.

\subsection{Charging interruptions on arbitrary names}

Process the trees in order. A completed raw pass supplies a bit.
When interrupted at level $\ell$, diagnose the first unequal
\emph{full} level. An interruption guarantees that such a mark exists.
To diagnose, binary search the interval of levels through $\ell$
using prefix comparisons. Each comparison uses
$\ceil{\log(8(k+1))}$ fresh parity bits and a reply. There are
at most $k$ splits. Independently verify equality before the
candidate and inequality at it with $64k$ fresh parities each.
If verification fails, repeat for at most $64k$ trials. On exhaustion
terminate the whole lookup with zero.

An entirely accurate trial has probability at least $7/8$ by the
union bound, since the split errors sum to at most $k/(8(k+1))$
and the verification errors fit the remaining slack. A false
acceptance requires a missed inequality. The probability of a
wrong diagnosis or exhaustion is bounded by
$64k\,2^{-64k}+8^{-64k}<\delta$ conditionally on any interruption.
The conditional expected cost is $O(k\log k)$ by the geometric
tail on trials.

Continue only if the diagnosed mark equals $\ell$, or precedes
$\ell$ and the child taken there was wrong relative to the sum
of the two \emph{true} letters at the visited vertex. Exchange the
true letters to test this. On continuation obtain the corrected
bit at a fixed leaf under the correct child. On any failed test
terminate the entire lookup with zero. On a legal pair, a correct
diagnosis always permits continuation since no unequal visit can
follow a correct choice at the mark. Finish the proposed address
with the independent residual test. On legal tuples a union bound
over raw passes, diagnoses and the last test gives ideal error at
most $(2k+1)\delta$. On invalid tuples even a wholly incorrect
address suffices for soundness by the residual test.

For arbitrary fixed names let $H$ count interruptions and $U_0$
count unaudited unequal visits. At most one interruption fails
to continue. Conditional on entry to a tree, a continued
interruption requires an audit at the fixed mark, a private
replacement by either party there, or a diagnosis error. This
holds on malformed data as well. If there is no mark there is
no interruption. Consequently
\begin{equation}\label{eq:interruption}
       \E H\le1+k(3/k+\delta)\le5,\qquad
       \E U_0=(k-1)\E H .
\end{equation}
The second identity conditions just before the audit of each
visited vertex, when actual disagreement is already determined.

Predict ordinary sends by the corresponding noisy law centered
on the receiver's letter. They cost zero on agreement and at most
$\log(bk)$ per direction otherwise. Use audit predictions as in
Lemma~\ref{le:ideal}, now with weight $2^{-2k}$. Matching audits
cost $O(1)$ altogether since there are at most $k2^k$ visits.
An interrupted audit costs $O(k)$ before diagnosis. Uniform
predictions suffice for diagnoses, corrections, leaf bits and
the residual test. By \eqref{eq:interruption} the expected total
charge on \emph{every} input is $O(k\log k)$. This also bounds the
supremum of internal information over priors. With all possible
search trials padded, the number of directed slots is $s=O(k2^k)$,
since the polynomial search length per tree is smaller than $2^k$.
All per-symbol charges are $O(k)$, and the laws are dyadic.

Apply Lemma~\ref{le:compile} when $2^{4k}\le N<2^{8k}$.
Its overhead apart from the linear slack is $o(N)$ and its
failure probability is $o(1)$, since
$s^2B^2/N=O(k^4 2^{-2k})$. The ideal vector error is at most
$N(2k+1)\delta\le(2k+1)2^{-24k}$. Post the $N$ answer bits.
This proves the whole-vector upper bound of Theorem~\ref{th:two}
on arbitrary input vectors.

\section{What a correct lookup reveals}\label{sec:lists}

We derive the lower bounds for \eqref{eq:lookup} in a form that
also applies to trees with varying parameters. Names $X,Y$ have
any specified base law $\pi$. The \emph{null lookup law} attaches
independent uniform tables $U,V$, independently of the names.
Keep the tables private. In this section $T$ denotes all public
messages, including the answer.

\begin{lemma}[Lists under the null law]\label{le:null}
For a protocol of pointwise error at most $10^{-3}$ let $I'$ be
its internal information under the null lookup law, with the
tables included in the inputs. There are lists computable from
$(X,Z,T)$ and $(Y,Z,T)$ with mean total length at most $8I'$.
At each legal base pair the probability under the null tables that
neither list contains the address is at most
$2(2/1000+1/|\mathcal G|)$. After privately sampling the two tables,
the protocol on base inputs has information at most $I'$ under $\pi$.
\end{lemma}
\begin{proof}
At a fixed legal $(x,y)$, plant $V_a=U_a+e_{xy}$ in the true cell
$a$, leaving the other entries free. The plant always accepts.
Under the null, at a fixed public seed and transcript, tape
factorization gives a product posterior on the two tables. Each
side can calculate its own posterior from its own base name and
the public record, by averaging its own likelihood against the
uniform table. Write $P_i,Q_i$ for the cell marginals. The
planted-to-null record likelihood at this base pair is
\[
                   |\mathcal G|\sum_z P_a(z)Q_a(z+e_{xy}).
\]
Clipping the densities at one shows this is at least one minus
the two marginal TV distances from uniform. Each party lists
all cells at distance at least $1/4$. If both lists miss, the
likelihood is at least $1/2$. The null acceptance probability
is at most $1/1000+1/|\mathcal G|$ and the planted rejection
probability at most $1/1000$. Split the miss event by the public
answer to obtain the stated bound.

Each listed marginal costs at least $1/8$ bit of entropy deficit
by Pinsker. Independence before the transcript and entropy
subadditivity bound the mean total deficit by
\[
 I(U;T\mid X,Y,Z)+I(V;T\mid X,Y,Z)\le I'.
\]
Indeed adding the opposite table to each conditioning can only
increase the indicated information, by initial independence.
Then apply the chain rule for the full inputs. For the base
information, for example,
$I(X;T\mid Y,Z)\le I(X;T\mid Y,V,Z)
\le I(X,U;T\mid Y,V,Z)$, and similarly for $Y$.
\end{proof}

\paragraph{Repetition and embedding.}
Independent constant repetition followed by majority lowers
pointwise error $1/3$ to $10^{-3}$ at a constant cost factor.
It multiplies information by at most the number of repetitions,
since the runs are independent conditional on inputs and tapes
made public, and conditioning only on one side permits entropy
subadditivity. Posting an extra bit adds at most two bits of
internal information.

For independent pairs $(X_i,Y_i)$, a one-coordinate protocol can
publicly sample $X_{<i},Y_{>i}$ and privately complete their
mates by the appropriate conditional laws, ignoring the extra
knowledge until after the original transcript. At index $i$ the
$X$-direction information is
\[
 I(X_i;T\mid Y_i,Z,X_{<i},Y_{>i})
 \le I(X_i;T\mid Y,Z,X_{<i}).
\]
The missing $Y_{<i}$ can be added because of conditional independence
before $T$. Sum forward in $X$ and backward in $Y$. Thus a uniform
embedding among $m$ pairs costs at most the original information
divided by $m$ on average. If a block protocol is pointwise correct
for the whole vector, the induced protocol is pointwise correct
for the embedded coordinate.

\begin{lemma}[Testing a list inside a group]\label{le:embed}
Suppose the base pairs are independent planted trees, with joint
legality probability $1-o(1)$ and $|\mathcal G|\to\infty$. Fix a
group of $m$ consecutive positions in a chosen ordering. Let $I_B$
be the sum of their forward $X$ and reverse $Y$ chain contributions
to the base transcript information. Truncate each list to empty if
it exceeds $L_0$. Choose $r<m$ distinct test positions uniformly in
the group. There are protocols on the individual trees of original
depth plus at most three bits, with mean information at most
\begin{equation}\label{eq:embed}
                     I_B/(m-r)+3
\end{equation}
and mean error at most
\begin{equation}\label{eq:testerror}
 \frac{m}{50(m-r)}+2L_0(49/50)^r+
 \frac{8I'}{L_0}+2(2/1000+1/|\mathcal G|)+o(1).
\end{equation}
The means include the choices of tests and remaining target.
\end{lemma}
\begin{proof}
Draw both names of the test positions publicly, then choose the
target uniformly from the remaining positions. Sample earlier
groups' $X$ and later groups' $Y$ publicly, completing their
opposite sides privately. In the remaining ordered positions in
this group apply the preceding embedding. Use the original protocol
with privately drawn tables, ignoring filler knowledge. Both players
can now compute the true pointer answers of the test positions for
free. Each filters its list by those answers. Choose a passing word
by a fixed ordering, giving Alice priority, and use a default if
both lists fail. Two availability flags and the chosen bit at the
target suffice. Each additional bit is sent by one side with private
tape consistent with the history. Its conditional law given both
inputs depends only on that side and the public history, by tape
factorization. Thus the three bits add at most three information bits.

For a fixed test set the full experiment before filtering has the
original law for every remaining target. In particular one can
analyze it by first drawing all names and the transcript, then the
tests, then the target. The chosen word is independent of the target
given the full experiment and the tests. A word wrong in at least
$m/50$ positions in the group passes with probability at most
$(49/50)^r$ by sampling without replacement. Otherwise it errs at
the target with probability at most $m/(50(m-r))$. The other terms
of \eqref{eq:testerror} pay for truncation by Markov, a missed
address by Lemma~\ref{le:null}, and illegality.

For the information calculation first condition on all opposite
names in each direction, adding the missing private fillers by
the independence just used in the embedding inequality. Within
the group, put tested $X$ names first in the forward chain, and
tested $Y$ names first in the reverse chain. The total contribution
of the group in either chain is unchanged, since its position among
groups is unchanged. Discard the nonnegative test terms and average
over the remaining indices. This gives \eqref{eq:embed}. The
publicly supplied test names are independent of the target pair.
\end{proof}

\subsection{Single copies, information and blocks}

\begin{proof}[Proof of Theorem~\ref{th:two}]
Use all $k$ trees as one group with the planted product law. The
true pointer word is uniform before restriction, so
$|\mathcal S|\ge(1-o(1))2^k$ by Lemma~\ref{le:density}. Amplify as
above. When $I'=O(k^2)$ take $L_0=k^3$ and
$r=\ceil{1000\log k}$. The error in \eqref{eq:testerror} is below
$1/20$ for large $k$. Thus a constant fraction of the resulting
single-tree protocols have error at most $1/6$.

For a one-copy depth $C\le k^2$ the amplified depth plus three
is at most $k^3$ eventually and $I'=O(C+1)$. Applying
Lemma~\ref{le:poly} to the low-error fraction and
\eqref{eq:embed} gives $C=\Omega(k^2)$. Larger depths already
meet this bound. For an arbitrary-depth protocol let $I_\nu$ be
its information on the null lookup law $\nu$. We may assume
$I_\nu\le k^2$. Since $I'=O(I_\nu+1)$,
Lemma~\ref{le:unbounded} in the same argument gives
$I_\nu=\Omega(k\log k)$. This uses a single prior for all protocols
of pointwise error $1/3$. The upper estimates in
Section~\ref{sec:total} now prove the asserted one-copy orders.

For block lower bounds we need a prior supported on zeros.
Let $\nu_0=\nu(\cdot\mid G_k=0)$ and $\rho=\nu(G_k=1)\le
2^{-|\mathcal S|}$. Applying the chain rule with the answer flag
in both directions, for every protocol
\[
 I_\nu\le 2h_2(\rho)+(1-\rho)I_{\nu_0}
       +\rho\bigl(2\log|\mathcal S|+2^{k+1}|\mathcal S|\bigr),
\]
where $h_2$ is binary entropy. On a one-input the base pair lies
in $\mathcal S$ and the two tables together use $2^{k+1}|\mathcal S|$
bits. The extra terms are $o(1)$, so the same information lower
bound holds under $\nu_0$.

Embed a uniform coordinate with zero-prior fillers. For the vector
take its coordinate, and for XOR or OR use the output directly.
Each gives a pointwise one-copy protocol of information at most
$2C/N$ at block cap $C$. For strict majority fix $\floor{N/2}$
one-inputs, leaving OR on the others. This proves the matching block
lower bounds. Finally for any sufficiently large $N$ take the
largest power of two $k$ with $2^{4k}\le N$. Then
$4k\le\log N<8k$ and the saving is of order
$k/\log k=\Theta(\log N/\log\log N)$.
\end{proof}

\section{A sharp ceiling for single-mark tree lookups}\label{sec:ceiling}

We specify the class to which the upper bound on the saving applies.
Use the singleton lookup \eqref{eq:lookup} with $k$ trees of depths
$2^{h_i}$ and arbitrary integer arities $b_i\ge h_i$. For fixed
$0<\alpha\le A$ suppose $k^\alpha\le h_i\le k^A$ and every occupied
dyadic bin $H\le h_i<2H$ contains at least $(\log k)^2$ indices.
The legal set is a product of tree-pair sets. Each requires a first
unequal level with the selected-subtree condition for the marked bit.
Require that the product has mass $1-o(1)$ under the independent
pointer laws and that each legal set contains the entire root
rectangle of Lemma~\ref{le:root}.

These assumptions hold for the raw-pass legality rule of
Section~\ref{sec:total} with the same rates and cutoff. Indeed
discard $J=0$ as well as the final $k^3$ levels in each tree. The
lost probability per tree, including total agreement at the
witness, is bounded by $(1+k^3)2^{-h_i}+b_i^{-b_i}$. The same
wrong-completion estimate applies. On the root rectangle a wrong
pass must survive $2^{h_i}-1$ unequal pairs without an audit, of
probability at most $(1-1/k)^{2^{h_i}-1}<2^{-32k}$ for large $k$.

\begin{theorem}[Ceiling for this class]\label{th:ceiling}
For any such family of total lookups $G$, uniformly in $N\ge1$ for
sufficiently large $k$,
\begin{equation}\label{eq:ceiling}
        \frac{N R_{1/3}(G)}{R_{1/3}(G^N)}
           =O_{\alpha,A}\left(\frac{\log(2+N)}{\log\log(4+N)}\right).
\end{equation}
When $h_i=k$ for every $i$, for some absolute $c'>0$,
\[
     R_{1/3}(G^N)=\Omega(Nk^2)\quad (1\le N\le 2^{c'k}).
\]
For polynomially bounded arities this short-block order is tight
after decreasing $c'$ if needed. Theorem~\ref{th:two} attains the
order of \eqref{eq:ceiling} across the class at every large $N$.
\end{theorem}

\subsection{Allocation of information across heights}

Let $C=R_{1/3}(G^N)$ and $d=1+C/N$. Amplify the block to error
$10^{-3}$ by a constant number of repetitions with coordinatewise
majority. If a majority of runs are entirely correct, this succeeds.
Embed a uniform outer coordinate using independent null lookup
fillers for any chosen base prior. The resulting one-copy protocol
has pointwise error at most $10^{-3}$, depth $O(C+N)$ and null
information $I'=O(d)$ by the forward and reverse chain rules.

For the planted base law we claim
\begin{equation}\label{eq:height}
 \sum_i h_i=O_{\alpha,A}\left(d\,\frac{\log(2+N)}{\log\log(4+N)}\right).
\end{equation}
We may take $d\le k^{A+2}$, since otherwise this is immediate.
Order the bins consecutively. Truncate the lists at
$L_0=k^{\ceil A+5}$. In each occupied bin of size $m$ take
$r=\ceil{C_A\log k}$ test positions for a sufficiently large
constant $C_A$. Then $r=o(m)$, and the distant-word and truncation
terms in \eqref{eq:testerror} are $o(1)$. As before at least
$(1-o(1))2^k$ legal names are possible. Apply Lemma~\ref{le:embed}
in each bin separately to the same base transcript. A constant
fraction of its embedded protocols have error at most $1/6$.
By Lemma~\ref{le:unbounded}, $I_B=\Omega(m\log H)$.

When $\log N\le c_* H/2$, the embedded depth $O(Nd)$ is at most
$2^{c_* H}$ for large $k$ since $H\ge k^\alpha/2$. Here use the
smaller absolute $c_*$ in Theorem~\ref{th:depth}. We obtain
$I_B=\Omega(mH)$ in this range. For equal heights $k$, taking
$c'=c_*/4$ gives the claimed short-block lower bound. If the
arities are polynomially bounded, the exponentially accurate
searches in Lemma~\ref{le:search} and the final residual test give
the upper bound by a union bound over the short block.

In all other bins $H<2\log N/c_*$. Since $H/\log H$ is eventually
increasing, $mH$ there is at most a constant times
$I_B\log(2+N)/\log\log(4+N)$. Sum over bins, using
$\sum_B I_B\le I'=O(d)$, to obtain \eqref{eq:height}.

\subsection{Unbounded arities and lists of suffixes}

The cost of a single revealed letter can exceed the whole height
estimate. Set $s_i=\floor{\frac12\log b_i}-1$, now ordering the
positions by nondecreasing $s_i$. Use the outer embedding again,
with a different prior. Restrict each tree to the rectangle of
Lemma~\ref{le:root} with independent uniform strings $X_i,Y_i$ of
length $s_i$, so that $A_i=\IP(X_i,Y_i)$ is the corresponding
address bit. Sample independent null tables. Truncate each list
at $L_1=\ceil{C_1d}$ for a sufficiently large absolute $C_1$.
By Lemma~\ref{le:null} and Markov the union misses with probability
less than $1/5$. Suppose Alice succeeds with probability at least
$2/5$, interchanging the players if necessary.

Let $T$ now include the independent public seed. The base inputs
$X,Y$ are independent before the transcript and independent conditional
on $T$ by rectangle factorization after the private table draws.
Consequently $I(X;T)+I(Y;T)=O(d)$ by the base information bound.
Set
\[
                   a_i=1-H(A_i\mid X,T,A_{<i}).
\]
We first prove
\begin{equation}\label{eq:ipdef}
                       \sum_i s_i a_i=O(d+k).
\end{equation}
Give $Y_{<i}$ in place of the coarser earlier answers. At fixed
$t,Y_{<i}$ the marginal $P$ of $X_i$ and conditional marginal $Q'$
of $Y_i$ are independent. Even with all of $X$ given, the conditional
law of $Y_i$ is $Q'$. Using
$1-h_2((1+u)/2)\le|u|$, the mean bit deficit is bounded by
\begin{equation}\label{eq:light}
 \E_{x\sim P}\left|\sum_y Q'(y)(-1)^{x\cdot y}\right|
 \le \frac{8}{s_i}\left(\KL(P\Vert U)+\KL(Q'\Vert U)\right)
                         +2^{-s_i/4},
\end{equation}
where $U$ is uniform on $s_i$ bits. To prove the inequality remove
points on each side of density $z>2^{s_i/4}$ relative to $U$.
Their mass is covered by the divergence terms, since
$z\log z-(z-1)/\ln2\ge (s_i/8)z$ there for $s_i\ge16$ and the
corrected summand is nonnegative everywhere. The minimum $s_i$
eventually exceeds this threshold. On the light subprobabilities,
Cauchy--Schwarz and orthogonality of the binary character matrix
give a bound
$2^{s_i/2}\|P_{\rm light}\|_2\|Q'_{\rm light}\|_2\le 2^{-s_i/4}$
since every retained mass is at most $2^{-3s_i/4}$. After averaging,
the $X$ deficits sum to at most $I(X;T)$ by subadditivity and
conditional independence from $Y_{<i}$. The $Y$ deficits sum to
$I(Y;T)$ by the chain rule. Since $s2^{-s/4}$ is bounded, this
proves \eqref{eq:ipdef}. On the indices $s_i\ge k^\alpha/4$
the residual sum is even $o(1)$.

For every suffix $i,\ldots,k$ project Alice's list to this suffix.
It succeeds with probability at least $2/5$. The same success-bit
entropy argument as in \eqref{eq:listFano}, with extra conditioning
on $A_{<i}$ only reducing entropy, gives
\[
       \sum_{j=i}^k a_j\ge (2/5)(k-i+1-\log L_1)-1
\]
whenever the right side is positive. Put
$v=\max(0,\floor{k-\log L_1-3})$. By nonnegativity the suffix
sum is at least $(2/5)(v-i+1)_+$. Multiply by $s_i-s_{i-1}$,
where $s_0=0$, and sum by parts. By \eqref{eq:ipdef},
\begin{equation}\label{eq:suffix}
               \sum_{i\le v}s_i=O(d+k),\qquad 2^{k-v}\le16L_1 .
\end{equation}

\begin{proof}[Completion of Theorem~\ref{th:ceiling}]
For a single copy solve the $v$ cheapest positions by
Lemma~\ref{le:search}. This costs $O(\sum_i h_i+\sum_{i\le v}s_i)$
with vanishing error on legal names. Enumerate the remaining
$2^{k-v}$ compatible words. For each candidate $a$ first check
the parity of $U_a+V_a$ on the fixed mask of legal base pairs
whose address is $a$, using two local bits. Discard parity zero.
On parity one, run fresh residual tests to the first detection
or $128k$ trials, accepting if all pass. If no cell accepts, reject.

On an exact singleton the initial mask passes exactly at the
true address. Thus at most one zero residual reaches the long
test, even if many false addresses contain the exact same
singleton. A nonzero residual needs at most four trials in mean
and survives with probability at most $(3/4)^{128k}$, small enough
to sum over $2^k$ words. On malformed pairs every residual is
nonzero. The expected cost after the searches is consequently
$O(2^{k-v}+k)$ on every input. Cap it at a sufficiently large
constant times this bound by Markov, keeping total error below
$1/3$. Equations~\eqref{eq:height} and \eqref{eq:suffix} give
$R_{1/3}(G)=O(\sum_i h_i+d)$.

Finally $C=\Omega(N)$. Choose one input vector for each answer
word and take the uniform distribution on these $2^N$ vectors.
At any fixed seed at most $2^C$ words can be correctly reported.
The required mean success is at least $2/3$, so $d=O(C/N)$.
This proves \eqref{eq:ceiling}.
\end{proof}

\section{Parity and majority of many copies}\label{sec:conseq}

The vector protocol in Theorem~\ref{th:two} gives high success on a
finite interval of block lengths. For parity we can go beyond this
interval by multiplying biases. For majority it suffices to stay
inside the interval and compare with the cost of one very accurate
answer.

\begin{corollary}[Failure of uniform strong XOR at linear cost]\label{co:xor}
For every $a,b>0$ there are finite total Boolean functions $G$ of
arbitrarily large $R_{1/3}(G)$ with the following property. For
every sufficiently large $u$ depending on $G$, a protocol of cost
at most $auR_{1/3}(G)$ computes the XOR of $u$ copies with success
strictly greater than $1/2+2^{-bu}$ on every input.
\end{corollary}
\begin{proof}
Take $G=G_k$ and $M=2^{4k}$. For large $k$ the protocol for $M$
copies has whole-vector error at most $1/4$. For $u\ge M$, split
the inputs into $l=\ceil{u/M}$ blocks, padding the last with known
zero-inputs. Use fresh independent coins in each block and report
the parity of all the answers. If $E_i$ indicates an error in
block $i$'s parity, then at each fixed input
\[
  2\Pr[\text{correct}]-1
  =\E(-1)^{\sum_i E_i}
  =\prod_{i=1}^l \E(-1)^{E_i}
  \ge 2^{-l}\ge 2^{-2u/M}.
\]
The cost is $O(lMk\log k)=O(uk\log k)$, while
$R_{1/3}(G_k)=\Theta(k^2)$. Choose $k$ large enough for the
cost comparison and $3/M<b$. Since $1+2u/M\le3u/M$, the claimed
success follows for every $u\ge M$.
\end{proof}

The two constants in a linear-cost strong XOR bound thus cannot
both be uniform over functions when interaction is unrestricted.
Yu~\cite{Yu} gives a strong XOR lemma for bounded rounds.
Iyer and Rao~\cite{IR} give an unrestricted communication bound
at a smaller budget. Sherstov~\cite{Sherstov} studies XOR in
information complexity.

\begin{corollary}[Majority and reduced error]\label{co:maj}
For every sufficiently large odd $u$ there is a finite total
Boolean function $G$ such that
\[
 \frac{R_{1/3}(\MAJ\circ G^u)+u\log u}
      {u R_{u^{-1/100}}(G)}
     =O\left(\frac{\log\log u}{\log u}\right).
\]
\end{corollary}
\begin{proof}
Choose the largest power of two $k$ with $2^{4k}\le u$ and set
$G=G_k$. Then $u<2^{8k}$. Taking majority of the public vector
costs $O(uk\log k)$ with error $o(1)$. Since $u^{-1/100}<1/3$
eventually, the single-copy cost at that error is at least
$R_{1/3}(G_k)=\Omega(k^2)$. Also $\log u<8k$, giving the bound.
\end{proof}

This answers the communication part of Sawettamalya's Open
Question~2~\cite[p.~4]{Saw} negatively for any lower-order additive loss
$o(uR_{u^{-1/100}}(G))$, including $O(u\log u)$. The information
counterpart is separate: the ideal protocol in Section~\ref{sec:total}
already achieves error at most $(2k+1)2^{-32k}<u^{-1/100}$ at
information cost $O(k\log k)$ under every prior.

\clearpage
\paragraph{Concluding remarks and exact finite checks.}
Theorem~\ref{th:nof} keeps the multiparty function fixed as the block
length grows, whereas Theorem~\ref{th:two} varies the two-party member
with the block length and Theorem~\ref{th:ceiling} shows that the
resulting $\Theta(\log N/\log\log N)$ factor is sharp throughout the
single-mark tree-lookup class. Determining the optimal asymptotic
direct sum saving over all total Boolean functions remains open.

The accompanying \texttt{verify\_certificates.py} checks $3{,}072$
conditional array laws, $36$ cuts on two-level trees and $262{,}144$
four-cell address tests, among other finite controls, using exact
rational arithmetic and outward-rounded bounds on logarithms and square
roots. All theorems above are proved analytically and independently of
these computations.

\begingroup
\small
\pdfbookmark[0]{References}{refs}

\endgroup
\end{document}